\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Pp}{\mathcal P}
\newcommand{\E}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\T}{\mathcal T}
\newcommand{\dd}{\mathrm d}
\newcommand{\Om}{\Omega^1}
\newcommand{\gp}{\mathbf p}
\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\ecl}{ecl}
\DeclareMathOperator{\td}{trdeg}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\spanq}{span_{\Q}}
\DeclareMathOperator{\spanc}{span_{\C}}
\DeclareMathOperator{\Loc}{Loc}
\title{Algebraic independence under iterated exponential inversion and applications to Euler's constant}
\author{Christopher D. Long}
\date{2 January 2027}
\hypersetup{pdftitle={Algebraic independence under iterated exponential inversion and applications to Euler's constant},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We study all iterated inverse images under $x\mapsto P(x)e^x$. Let $K$ be the algebraically closed field obtained from ordinary periods by adjoining logarithms of Gamma values at positive rational arguments and averaged CM heights. Assume a relative differential Schanuel formula. For a nonconstant polynomial over $K$ other than a monomial of degree at least two, start with all preimages outside $K$ of nonzero elements of $K$ and then take every inverse branch. The resulting values are jointly algebraically independent over the elementary exponential and logarithmic closure of the periods. For real coefficients and upper half-plane starting values, independence persists after adjoining any one real number. Assuming also a comparison for special values, we construct a field containing these upper half-plane trees over $K$, closed under further implicit equations, over which Euler's constant is transcendental. Its exclusion from the full exponential algebraic closure remains open.
\end{abstract}

\section{Iterated inversion}
The inverse of $x\mapsto xe^x$ is the multivalued Lambert function. We ask whether repeated inversion creates algebraic relations, allowing distinct targets, all branches and arbitrary finite depths in the same relation. Our first result treats $P(x)e^x$ and permits elementary exponentials and logarithms in the coefficient field. A second result uses conjugation to separate a field of implicit solutions from real constants.

Let $k=\overline{\Q}\subset\C$ and let $\Pp$ be the algebraic closure in $\C$ of the field of ordinary Kontsevich--Zagier periods. Throughout, $\acl$ means algebraic closure in $\C$. Write $\E=\ecl(\Pp)$ in the complex exponential field. A witness for membership in $\E$ is a finite nonsingular system of exponential polynomial equations over $\Pp$ with the specified number among the solution coordinates. This closure contains every value obtained by iterating algebraic operations, exponentials and logarithms, on all branches.

One application concerns whether Euler's constant $\gamma$ lies outside $\E$. The independence of $\gamma$ and $\log(2\pi)$ over the mixed period field of an arithmetic tensor curve \cite[Section 131]{atc} illustrates a difficulty. The second number belongs to $\E$ and even has exponential in $\Pp$. Algebraic independence over that mixed field alone cannot distinguish the two cases.

For a CM field $M$ with maximal totally real field $F$, write $H_{M/F}$ for the mean stable Faltings height over its CM types with full ring of integers, in the normalization of \cite[Theorem A]{aghmp}. Put
\begin{equation}\label{eq:base}
 K=\acl\Pp\big(\log\Gamma(r), H_{M/F}: r\in\Q_{>0},\ M\text{ CM}\big).
\end{equation}
Use real logarithms here. Let $\T$ be the least algebraically closed field containing $\Pp$ closed under exponentiation and all logarithms. We shall have $K\subseteq\T\subseteq\E$.

For a nonconstant $P\in K[X]$ put $p(x)=P(x)e^x$. Let $U$ consist of all $w\notin K$ with $p(w)\in K^\times$, together with every iterated inverse image of these $w$ under $p$. When $P$ is real, let $S$ denote the analogous set obtained by requiring $\operatorname{Im}w>0$ at the first level only.

\begin{theorem}\label{th:main}
Assume (R) below and exclude $P=aX^m$ for $m\ge2$. The elements of $U$ are jointly algebraically independent over $\T$. For $P$ real the elements of $S$ are jointly algebraically independent over $\T(c)$ for any one real number $c$. For $P=X$, every solution at a nonzero algebraic argument lies outside $K$.

For real $P$ assume also (A). Then $\gamma$ is transcendental over $\acl K(S)$. There is an algebraically closed field $B$ with
\[
 K(S)\subseteq B\subseteq\E,\qquad B\cap\overline B=K,
\]
where a bar on a field denotes complex conjugation. For every $b\in B\setminus K$ and every irreducible $H\in K[X,Y]$ involving both variables, all complex solutions of
\begin{equation}\label{eq:H}
                       H(x,b e^{-x})=0
\end{equation}
belong to $B$ together with their exponentials. In particular $\gamma$ is transcendental over $B$.
\end{theorem}

For example, with $P=X$ take all the upper half-plane solutions of $we^w=1$, then all their inverse images under $x\mapsto xe^x$ to every finite depth. Each value may also be used as $b$ in $e^x(x^2+1)=b$ or $e^{2x}(x^3-x)=b^2$. The field in the theorem contains every resulting root. Corollary~\ref{cor:elementary} shows that it can be combined with iterated ordinary exponentiation in specified directions. The statement about $\T(\gamma)$ is independence of the vertices over a coefficient field. It does not decide whether $\gamma$ belongs to $\T$.

\subsection{Inputs and earlier work}
We use two separate inputs.

\noindent\textbf{(A)} We assume Proposition 37.2 and Corollary 131.2 of OpenAI's arithmetic tensor curve paper XXIX \cite{atc}, with its realizations of the Artin and Tate systems. The first preserves ordinary comparison entries. The second gives independent logarithmic coefficients over the mixed comparison field.

\noindent\textbf{(R)} Put $\LL=\log k^\times$, using all branches. In $\Om_{\C/\Pp}$ we assume, for every finite tuple $z$, that
\begin{equation}\label{eq:R}
 \omega(x)=\dd x-\frac{\dd(e^x)}{e^x},\qquad
 \rk_\C\{\omega(z_i)\}_i=\dim_\Q\big((\LL+\spanq z)/\LL\big).
\end{equation}

The first input gives the arithmetic exclusion over $K$. The second controls all subsequent constructions. For (R) see \cite[Corollary 8.3]{relative} with its extra hypothesis, or use the joint comparison of \cite[Proposition 7.1]{mixed} subject to \cite[Theorem 7.6(ii)]{zp}. Indeed, for paths from $1$ to $e^{z_i}$ on the multiplicative group the discrepancy on a derivation is $\omega(z_i)/(2\pi i)$. On a smooth model of the joint endpoint locus the winding vectors about the boundary divisors span the rational annihilator of the constant monomials. This follows by taking divisors on a smooth projective compactification, where a function with zero divisor is constant. The constant monomials are exactly the integral rows pairing into $\LL$. This gives \eqref{eq:R} by surjectivity of joint comparison. We take (R) explicitly as input.

Le Blanc \cite[Sections 8--9]{leblanc} treats Stirling and Hurwitz constants. The simultaneous use of Artin rows and Stieltjes constants already appears in \cite[Section 10.2]{heights}. We give the field calculation required here. The finite tight spaces and their smallest fields in \cite[Sections 2--5]{towers} have antecedents in the theory of strong extensions \cite{ahkk,kirbyfp}. The nested systems in \cite{nested,scalar,welfare} concern the number of simultaneous unknowns needed to generate a value. Here every inversion uses one unknown. The problem is to exclude relations among all the answers over an enlarged base. Our companion manuscript \emph{Relative Schanuel over implicit period fields and periods over exponential algebraic closure} concerns ordinary period equations and geometric monodromy. We share the differential formulation (R) and use no theorem from that manuscript. Our differential description also applies to tests using arbitrary auxiliary arguments. Wang \cite[Theorem 2]{wang} treats numerical Lambert values at algebraic arguments over the elementary numbers. Jaoui and Kirby \cite[Corollary 5.12]{jk} treat solution functions over $\C(z)$. For the use of conjugation to bound transcendence degree see Krisman \cite[Lemma 2.1]{krisman}. Here we construct the field and control its intersection with its conjugate throughout the adjunction of implicit solutions.

\section{An arithmetic starting field}
\begin{proposition}\label{p:gamma}
The generators in \eqref{eq:base} have exponentials in $\Pp$. Under (A), all ordinary Stieltjes constants, including $\gamma$, are jointly algebraically independent over $K$. Moreover $\gamma$ is transcendental over
\begin{equation}\label{eq:jets}
 \acl K\big(\zeta^{(j)}(-n,r):n,j\ge0,\ r\in\Q_{>0}\big).
\end{equation}
Here $\zeta(s,r)$ is the Hurwitz zeta function. We make no inclusion assertion for the entire field \eqref{eq:jets} in $\E$.
\end{proposition}
\begin{proof}
For $r=a/q>0$ with $a,q$ positive integers,
$\Gamma(r)^q=\Gamma(a)\prod_{j=1}^{q-1}\mathrm B(jr,r)$ by telescoping. The beta integrals are periods. Exponentials of stable Faltings heights lie in $\Pp$ by the determinant formula \cite[(2)]{heights}, since the determinant and its complex conjugate have entries from ordinary comparisons and clearing denominators takes an integral power. The same holds for the arithmetic means $H_{M/F}$. Thus $K$ is stable under conjugation and lies in $\acl\Pp(\log\Pp^\times)$.

For a nonzero meromorphic germ $f(z)=a z^m(1+O(z))$ put
\[
 J_d(f)=[z^d]\log\big(f(z)/(a z^m)\big),\qquad d\ge1.
\]
For an Artin representation $\rho$, use the finite $L$-function, with the label chosen to match the Frobenius convention. By \cite[Corollary 131.2]{atc} we may take one label from each pair $U,U^\vee(1)$, retaining every $J_d$ for the chosen member of each two-element pair, together with $\xi=\gamma+\log(2\pi)$. They are jointly algebraically independent over $\Pp$, since the field of ordinary periods lies in the comparison field by \cite[Proposition 37.2]{atc} and algebraic extension preserves independence. Every assertion about an infinite list concerns its finite sublists.

First take $\Q(1)$ and all nontrivial irreducible Artin representations at zero. These occupy distinct pairs since the Artin labels have weight zero and their partners have weight $-2$. For $\Q(1)$ the normalized germ is
\[
 z\zeta(1+z)=1+\sum_{j\ge0}(-1)^j\gamma_j z^{j+1}/j!.
\]
The change from its logarithmic coefficients to the $\gamma_j$ is triangular with nonzero diagonal. Replace $\xi$ by $\ell=\log(2\pi)$ since $\gamma_0=\gamma$.

Write $J(\rho)=J_1(L(z,\rho))$, extended additively to sums. The averaged Colmez theorem \cite[Theorem A]{aghmp} gives, for $d=[F:\Q]$ and $\psi$ induced to $\Q$ from the quadratic character of $M/F$,
\[
 H_{M/F}=-\tfrac12 J(\psi)-\tfrac14\log |D_M/D_F|-\tfrac d2\ell,
\]
where $D_M,D_F$ are the discriminants. This character is totally odd, so it has no trivial summand. Its $L$-value at zero is nonzero, as also follows from the orders at zero of the two Dedekind zeta functions. The use of induction and the normalization are as in \cite[proof of Lemma 18]{heights}.

For the Gamma logarithms and for later use, let $\chi$ be a primitive Dirichlet character. At $s=-n$, $n\ge0$, the first nonzero Laurent coefficient of $L(s,\chi)$ lies in $\Pp$. At nonzeros this follows from the Bernoulli formula. At a trivial zero the functional equation \cite[Sections 25.11 and 25.15]{nist} expresses the leading coefficient through algebraic factors, powers of $\pi$ and $L(1+n,\bar\chi)$. The latter is a period for $1+n>1$ or $\chi$ nonprincipal, by integrating
\[
 \frac{(-\log t)^n}{n!}\frac{\sum_{a=1}^q\bar\chi(a)t^{a-1}}{1-t^q}
\]
from $0$ to $1$ and writing each logarithm as an integral. At $n=0$ the principal primitive series has value $-1/2$. Finite Euler factors have Taylor coefficients in $\Pp$ at these points, even when the factor vanishes. Consequently every Taylor coefficient at $-n$ is a polynomial over $\Pp$ in the $J_d$ at that point, by exponentiating the normalized series. This holds also for imprimitive series using the primitive $J_d$.

For $(a,q)=1$ and $1\le a\le q$, use character orthogonality
\[
 \zeta(s,a/q)=\frac{q^s}{\varphi(q)}\sum_{\chi\bmod q}\bar\chi(a)L(s,\chi).
\]
Positive rational shifts add only elementary terms with derivatives in $\Pp$ at the integers. At zero the first derivative needs at most $J_1$ for each primitive series. For the trivial label $J_1(\zeta(z))=\ell$. By Lerch's formula \cite[(25.11.18)]{nist}, $\log\Gamma(r)=\zeta'(0,r)+\ell/2$. This proves the assertion for the Stieltjes constants.

For \eqref{eq:jets} make a different choice. Take all irreducible Artin labels at shifts $-n$, $n\ge0$, including the trivial label. Their weights are $2n$ and their partners have negative weights. The coefficients used for the heights are still present. Keep $\xi$ and replace it by $\gamma=\xi-\ell$ using the trivial row at zero. The preceding Taylor expansion now proves the assertion.
\end{proof}

The CM heights give a genuine enlargement. Let $F=\Q(\theta)$ with $\theta^3-4\theta+1=0$. This irreducible polynomial has discriminant $229$, so its splitting field is totally real with group $S_3$. Put $M_p=F(\sqrt{-p})$ for primes $p$. If $\chi_p$ belongs to $\Q(\sqrt{-p})$ and $V$ is the standard plane of $S_3$, the induced character is $\chi_p\oplus(V\otimes\chi_p)$. The planes for distinct primes are inequivalent. Otherwise $\chi_p\chi_q$ would be a self-twist of $V$ and would factor through $S_3$ by restriction to its kernel. Its quadratic field $\Q(\sqrt{pq})$ is distinct from $\Q(\sqrt{229})$. Thus the heights $H_{M_p/F}$ are jointly independent over $\acl\Pp(\log\Gamma(\Q_{>0}))$ by the first choice of labels, since the Gamma logarithms use only one-dimensional rows.

\section{The least space of arguments}

Assume (R) from now on. Write $\gp(x)=(x,e^x)$ in $G=\mathbb G_a\times\mathbb G_m$, with group law written additively. For a field $A=\acl A\supseteq\Pp$ put
\[
 D_A=\{x:\gp(x)\in G(A)\},\qquad
 V(A)=\spanc\{\dd a:a\in A\},\qquad
 W(U)=\spanc\{\omega(u):u\in U\}.
\]
The spaces $D_A$ are rational vector spaces. All differentials here are over $\Pp$. We have $D_{\Pp}=\LL$ by (R) and the ordinary period integral for a logarithm of an algebraic number. Also (R) identifies $W(\C)$ with $\C\otimes_\Q(\C/\LL)$, so $W$ preserves sums and intersections of rational spaces containing $\LL$. In particular the identification specifies a rational structure independently of any choice of basis.

We call $A$ \emph{tight} if $V(A)=W(D_A)$. Such a field lies in $\E$ by Kirby's characterization \cite[Theorem 1.1]{kirby}. Indeed the exponential derivations over $\Pp$ are precisely the linear functionals on $\Om_{\C/\Pp}$ vanishing on $W(\C)$. Thus
\begin{equation}\label{eq:kirby}
                    a\in\E\quad\Longleftrightarrow\quad \dd a\in W(\C).
\end{equation}
We freely use $x\in A\Longleftrightarrow\dd x\in V(A)$ and the differential criterion for algebraic independence in characteristic zero. They follow by extending a transcendence basis.

\begin{lemma}\label{l:lattice}
Tight fields are closed under intersections, algebraically closed composita and directed unions. For tight $A,C$,
\begin{equation}\label{eq:sum}
 D_{\acl(AC)}=D_A+D_C,\qquad D_{A\cap C}=D_A\cap D_C,
\end{equation}
and $A,C$ are linearly disjoint over $A\cap C$. For a finite tuple $z$ and a tight $A$, the rank of the $\omega(z_i)$ over $A$, meaning their rank in $\Om_{\C/A}$, equals
\[
 r_A(z)=\dim_\Q((D_A+\spanq z)/D_A).
\]
If $\td_A A(\gp(z))=r_A(z)$, then $\acl A(\gp(z))$ is tight with argument space $D_A+\spanq z$.
\end{lemma}
\begin{proof}
The intersection of the two differential spaces is $W(D_A\cap D_C)$, which is contained in $V(A\cap C)$. The reverse inclusion in the intersection is automatic. A transcendence basis of $A$ over $A\cap C$ thus remains independent over $C$. Since the base is algebraically closed, regularity gives linear disjointness. For the compositum its differential space is $W(D_A+D_C)$, proving the sum assertion by (R). Directed unions follow by finite support. Quotienting by $V(A)$ gives the rank. Under the dimension equality the new forms span all the additional field differentials, so (R) again identifies the argument space.
\end{proof}

In particular $\acl\Pp(\log Y)$ is tight with argument space $\LL+\spanq\log Y$ for any $Y\subseteq\Pp^\times$, since each finite list has transcendence degree at most its rank after clearing denominators. Apply this with $Y$ the exponentials of the generators in \eqref{eq:base}. We obtain
\begin{equation}\label{eq:K}
                 K\text{ tight},\qquad \exp D_K\subseteq\Pp^\times.
\end{equation}
For $z\in\Pp^\times$ this gives the exact test $\log z\in K$ if and only if some positive power of $z$ belongs to $k^\times\langle Y\rangle$.

\begin{theorem}\label{th:support}
For $a\in\E$ there is a least rational space $U_a\supseteq\LL$ for which $\dd a\in W(U_a)$. It is finite-dimensional modulo $\LL$. If $u_1,\ldots,u_m$ lift a basis, then
\begin{equation}\label{eq:F}
 F_a=\{b:\dd b\in W(U_a)\}=\acl\Pp(\gp(u_1),\ldots,\gp(u_m)),
 \quad \td_{\Pp}F_a=m.
\end{equation}
It is the least tight field containing $a$ and $D_{F_a}=U_a$. The graph points in \eqref{eq:F} give a nonsingular exponential system over $\Pp$ with $a$ as an algebraic output.
\end{theorem}
\begin{proof}
By \eqref{eq:kirby} there is a finite expression, and taking intersections gives a least space. Write
\begin{equation}\label{eq:min}
                \dd a=\sum_{j=1}^m c_j\omega(u_j).
\end{equation}
The $c_j$ are rationally independent, since otherwise a rational change of basis would shorten the expression. The case $m=0$ gives $F_a=\Pp$. In the remaining case take the exterior differential in the algebraic de Rham complex of the field extension. All $\omega(u_j)$ are closed, hence
$\sum_j\dd c_j\wedge\omega(u_j)=0$. Extend the independent $\omega(u_j)$ to a basis and compare mixed wedge coefficients. This gives $\dd c_j\in W(U_a)$ for each $j$.

The set $F_a$ is an algebraically closed field by the product rule and separability. It contains the $c_j$ and $a$. Put $y_j=e^{u_j}$. Passing to differentials over $F_a$ gives
\[
                  \dd\Big(\sum_j c_j u_j\Big)=\sum_j c_j\,\dd y_j/y_j .
\]
This identity holds already in the function field $F_a(u,y)$ by separability. On a smooth projective model over $F_a$ the residue at any prime divisor gives $\sum_j c_j\operatorname{ord}(y_j)=0$. Rational independence forces each order to vanish. Projectivity gives $y_j\in F_a$, also immediate in dimension zero. Now $\dd u_j=\omega(u_j)+\dd y_j/y_j$ belongs to $W(U_a)$. Hence all the graph coordinates lie in $F_a$. Their differentials span a space of dimension at least $m$ by (R) and at most $m$ by definition of $F_a$. This proves \eqref{eq:F}, tightness and the description of $D_{F_a}$. Minimality follows by applying the definition of $U_a$ to any tight field containing $a$.

The $\Pp$-locus of $\gp(u)$ has dimension $m$ and the point is smooth by genericity. The map on its tangent space with rows $\dd X_i-\dd Y_i/Y_i$ has rank $m$ there by (R). Its kernel on the ambient space is the tangent space of the analytic exponential graph. Choose $m$ defining equations whose differentials give a basis of the conormal space. Substitution $Y_i=e^{X_i}$ gives an invertible Jacobian. Adjoin a separable equation for $a$ over the graph coordinates, clearing denominators nonzero there. This supplies the asserted system.
\end{proof}

In any witness, include the arguments of all exponential operations, even those nested in other expressions. Modulo their $\omega$-forms, differentiation obeys the exponential chain rule on every expression used. The nonsingular Jacobian forces $\dd a$ to vanish there, so the arguments span $U_a$ or a larger space modulo $\LL$. The theorem achieves the minimum. The smallest tight field for a tight presentation is familiar from \cite[Section 5]{towers}. The residue argument proves that the least differential expression itself gives such a presentation.

\begin{corollary}\label{c:rank}
If $\gamma\in\E$, write $U=U_\gamma$. Then $U$ is conjugation-stable and, under (A), $U\not\subseteq D_K$. For every tight $A$ and tuple $z$ the rank of $\omega(z)$ in $\Om_{\C/A(\gamma)}$ is
\begin{equation}\label{eq:loss}
 r_A(z)-\mathbf1_{\{U\not\subseteq D_A,\ U\subseteq D_A+\spanq z\}} .
\end{equation}
If $\gamma\notin\E$, the rank is $r_A(z)$ for every such test. In either case, under (A) there is a single conjugation-stable rational subspace $L\supseteq D_K$ of codimension at most one in $\C$ such that $\gamma$ is transcendental over every tight $A$ with $D_A\subseteq L$. All tests on $z\subseteq L$ over these $A$ retain full rank after adjoining $\gamma$.
\end{corollary}
\begin{proof}
Conjugation preserves $\Pp$ and the path forms, and fixes $\gamma$. Apply minimality and Proposition~\ref{p:gamma}. Quotient $W(\C)$ first by $W(D_A)$, then by the image of $\C\,\dd\gamma$. A rank drops exactly when that line survives the first quotient and lies in the span of the test. This proves \eqref{eq:loss}. If the differential is outside $W(\C)$ no rank drops and one can take $L=\C$. Otherwise separate $U$ from $D_K$ by a rational functional vanishing on $D_K$ and nonzero on some vector of $U$. At least one of its even and odd parts under conjugation has the same property. Its kernel works by \eqref{eq:loss} and Theorem~\ref{th:support}.
\end{proof}

\section{All inverse branches after the first step}

We prove the independence assertions in Theorem~\ref{th:main}. Here $\bar S$ denotes complex conjugation, and a vertex has parent $p(x)$.

\begin{theorem}\label{th:tree}
Let $P\in K[X]$ be nonconstant, excluding $aX^m$ for $m\ge2$. Both $U$ and the family $(e^x)_{x\in U}$ are algebraically independent over $\T$, each family taken separately. If $P$ is real, then $S$ and $\bar S$ are disjoint and each is algebraically independent over $\T(c)$ for any one real number $c$. In this case $\gamma$ is transcendental over $\acl K(S)$ under (A).
\end{theorem}
\begin{proof}
Start with distinct first vertices in $U$. Consider finite lists closed under taking predecessors, ordered by depth and listing each child of a given parent just once. As we proceed we prove that every new vertex is outside $K$. A later vertex cannot repeat a first vertex, since their parents would lie outside and inside $K$, respectively. A repetition between later vertices would force equal parents by applying $p$, contrary to the ordering and the convention for children. Thus each new vertex is distinct and its parent nonzero.

Suppose the earlier vertices $x_i$ are algebraically independent over $K$. For a new vertex $y$ we have
\[
              e^{x_i}=p(x_i)/P(x_i),\qquad e^y=p(y)/P(y),
\]
with each parent a nonzero constant in $K$ or an earlier variable. If all arguments are rationally independent modulo $D_K$, Lemma~\ref{l:lattice} gives algebraic independence of the enlarged list, since its exponentials belong to its field. Earlier arguments are independent modulo $D_K$ since $D_K\subseteq K$.

Suppose instead $y=d+\sum_i q_i x_i$ with $d\in D_K$ and $q_i\in\Q$. At least one $q_i$ is nonzero. Otherwise $y$ and $e^y$ lie in $K$, violating either the seed condition or $p(y)\notin K$. For a common positive denominator $N$,
\[
 P(y)^N=e^{-Nd}p(y)^N
               \prod_i\big(P(x_i)/p(x_i)\big)^{Nq_i}.
\]
In the polynomial ring on the earlier vertices over $K$, invert all $x_i$ and $P(x_i)$. The right side is a unit. Every linear factor of $P(d+\sum q_i x_i)$ must therefore be associated to a polynomial in a single variable. Thus $y=d+qx$ with one earlier $x$ and $q\ne0$. We have
\begin{equation}\label{eq:parent}
 e^{Nd}P(d+qx)^N p(x)^{Nq}=p(y)^N P(x)^{Nq}.
\end{equation}
Compare degrees in $x$ as rational functions. Writing $m=\deg P$, this gives $m=\mathbf1_{\{p(y)=x\}}+mq$. If $p(y)\ne x$, then $q=1$ and $P(X+d)$ is proportional to $P(X)$. A nonempty finite set of roots in characteristic zero has no nonzero translation preserving it. This forces $y=x$, which was excluded.

If $p(y)=x$, then $m>1$ and $q=(m-1)/m$. At every nonzero root of $P$ the multiplicity on the right divided by $N$ is $q$ times its multiplicity in $P$. This must be integral, so any such root has multiplicity $m$. Then the right side has two distinct zeros in $x$, while the left side has only one. The remaining possibility is the excluded monomial. This completes the induction.

For every finite list as above its exponentials are also algebraically independent over $K$. Indeed, knowing them makes successive recovery of $x$ algebraic by the nonconstant equation $P(x)=p(x)/e^x$. We next show that both independences persist over $\T$.

Start at $A=K$ and take steps $A'=\acl A(t,e^t)$ where either $t\in A$ or $e^t\in A$. All these fields are tight by Lemma~\ref{l:lattice}. If $t\notin D_A$, its class is independent of the earlier vertex list modulo $D_A$. For $t\in A$ this follows from independence of the vertices over $A$ by writing out a putative relation. For $e^t\in A$ exponentiate the relation after clearing denominators and use independence of the exponentials over $A$. Thus the rank over $A$ gives one more transcendence degree for the combined list than for the vertices. Both independences persist over $A'$ by the same algebraic recovery. If $t\in D_A$ nothing changes. Finite sequences and their directed union give $\T$, since $K$ lies between $\Pp$ and $\T$.

Now suppose $P$ is real. Conjugation preserves the parent map, so $\bar S$ starts at the lower half-plane vertices. The no-repetition argument separates the two subsets of $U$. For $A=K$ or $\T$, the fields $\acl A(S)$ and $\acl A(\bar S)$ intersect in $A$ by joint independence. They are conjugate. For a real number $c$, membership in either implies membership in $A$. For $K$ use Proposition~\ref{p:gamma} with $c=\gamma$. For $\T$, either $c$ is already in the base or it is transcendental over each of the two fields. Both cases give the independence over $\T(c)$.
\end{proof}

For $P=X$ and $b\in k^\times$, a root $x\in K$ would belong to $D_K$. By \eqref{eq:K}, $e^x\in\Pp$, so $x=b/e^x\in\Pp$. Then $x\in D_{\Pp}=\LL$ and $e^x\in k$, forcing $x\in k^\times$, contrary to Hermite--Lindemann. This proves the seed assertion in Theorem~\ref{th:main}.

The polynomial exception is necessary. For $P=X^2$, take an upper half-plane root $u$ of $ue^u=2$ and set $x=2u$. Such roots exist, for instance by the great Picard theorem at infinity applied to $ze^z$, which takes zero only once and has only one real preimage of $2$. Then $x\notin K$, $x^2e^x=16$ and $u^2e^u=x$. Two successive vertices are rationally proportional.

\section{Fields separated from their complex conjugates}

We give the argument for arbitrary finite systems. An extension $A\subsetneq A'$ of tight fields is called simple here if $\td_A A'<\infty$ and there is no tight field strictly between them. If $x$ lifts a rational basis of $D_{A'}/D_A$, then
\begin{equation}\label{eq:basis}
           A'=\acl A(\gp(x)),\qquad \td_A A'=|x|.
\end{equation}
Indeed the additional differentials are spanned freely by the $\omega(x_i)$ modulo $V(A)$, so the graph field already realizes the full dimension. Conversely any tuple of independent classes with the dimension equality gives a tight extension by Lemma~\ref{l:lattice}. For a simple extension the locus $X=\Loc_A\gp(x)$ is the smallest algebraic variety over $A$ containing the graph tuple, viewed in $G^{|x|}$. Say that it descends to $K$ after translation if $X-\gp(d)$ is defined over $K$ for some $d\in D_A^{|x|}$. The translating point must be on the exponential graph.

\begin{theorem}\label{th:extend}
Let $K$ be any conjugation-stable tight field. Suppose a tight $B_0\supseteq K$ satisfies
\begin{equation}\label{eq:conditions}
 B_0\cap\overline{B_0}=K,\qquad
 D_{B_0}\cap K=D_K,\qquad
 \exp(D_{B_0})\cap K^\times=\exp(D_K).
\end{equation}
There is a tight $B\supseteq B_0$ satisfying these same conditions such that every simple tight extension of $B$ has locus descending to $K$ after translation, for every basis as in \eqref{eq:basis}. In particular
\begin{equation}\label{eq:axes}
              B=K+D_B,\qquad B^\times=K^\times\exp(D_B).
\end{equation}
Every root in \eqref{eq:H} for $b\in B\setminus K$ belongs to $D_B$.
\end{theorem}
\begin{proof}
Choose $B$ maximal among the tight fields containing $B_0$ and satisfying \eqref{eq:conditions}. Unions of chains work since all conditions are checked on finite lists. Consider a simple extension $B_1$ of $B$, and write $B_0^*=B$, $B_1^*=B_1$.

First suppose $D_{B_1}$ has a new argument $u\in K$ or a new argument $u$ with $e^u\in K^\times$. Here new means $u\notin D_B$. Each gives a tight intermediate extension of dimension one by adjoining $\gp(u)$, by Lemma~\ref{l:lattice}. Simplicity forces $|x|=1$. In either case $u=d+qx$ for $d\in D_B$, $q\in\Q^\times$. Translate $x$ to $x+d/q=u/q$. Its first or second coordinate belongs to $K$, since $K$ is algebraically closed. By dimension one the translated locus is the whole corresponding coordinate fiber, defined over $K$.

In the other case both conditions involving the coordinate projections persist. Maximality forces $B_1\cap\overline{B_1}\ne K$. Choose $i,j\in\{0,1\}$ with $i+j$ least such that $C=B_i^*\cap\overline{B_j^*}$ strictly contains $K$. Conjugating and interchanging the indices if necessary gives $i=1$. By minimality $B\cap\overline{B_j^*}=K$, so $B$ and $\overline{B_j^*}$ are linearly disjoint over $K$. The field $C$ is tight and $\acl(BC)$ lies strictly above $B$ inside $B_1$. By simplicity and \eqref{eq:sum},
\[
                B_1=\acl(BC),\qquad D_{B_1}=D_B+D_C.
\]
Write $x=d+v$ with $d$ in $D_B^{|x|}$ and $v$ in $D_C^{|x|}$. The coordinates of $\gp(v)$ lie in $\overline{B_j^*}$. Linear disjointness shows that their locus over $B$ is the base change of their locus over $K$. This proves descent after translation.

For $t\in B$ with $e^t\notin B$, adjoining its graph gives a simple extension with vertical locus. Descent says $t-d\in K$ for some $d\in D_B$. For $e^t\in B$ with $t\notin B$ the horizontal locus gives $e^t/e^d\in K^\times$. This proves \eqref{eq:axes}.

Lastly let $H(x,b e^{-x})=0$ as in the statement. Its curve is irreducible over $B$ since $K$ is algebraically closed, and inverting and scaling the second variable are automorphisms of the multiplicative factor. If $\gp(x)\notin G(B)$, the graph point has transcendence degree one, so defines a simple tight extension. Its translated equation for some $d\in D_B$ is
\[
                      H(X+d,(b/e^d)Y^{-1})=0
\]
over $K$ up to a scalar. Indeed the principal prime ideal has a generator over $K$ and a Laurent monomial unit can be removed by fixing the extreme $Y$-powers. Write $H=\sum_j h_j(X)Y^j$. Choose a nonconstant $h_j$. The ratio of the coefficient of $X^{\deg h_j-1}$ to the leading coefficient after translation is the original ratio plus $(\deg h_j)d$, so $d\in K$. The first coordinate condition forces $d\in D_K$. Comparing leading coefficients at two different $Y$-powers gives a nonzero power of $b/e^d$ in $K$. Thus $b\in K$, a contradiction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Use $K$ from \eqref{eq:base}, any allowed real $P$ and $B_0=\acl K(S)$. Theorem~\ref{th:tree} gives the required intersection. Every finite list closed under predecessors gives a tight extension with new directions spanned by its vertices, by Lemma~\ref{l:lattice} and the parent identities. Consequently $D_{B_0}=D_K+\spanq S$. Algebraic independence of the vertices gives $D_{B_0}\cap K=D_K$ and independence of their exponentials gives the last condition in \eqref{eq:conditions}. Apply Theorem~\ref{th:extend}. Every real element of $B$ lies in $K$. Proposition~\ref{p:gamma} finishes the proof.
\end{proof}

\subsection{Adjoining the elementary operations}
We return to the tight field $B$ constructed in the proof of Theorem~\ref{th:main} and $K$ in \eqref{eq:base}.

\begin{corollary}\label{cor:elementary}
For any algebraically closed field $K\subseteq L\subseteq\T$ and real $a$ one has
\begin{equation}\label{eq:trans}
           a\in\acl(BL)\quad\Longleftrightarrow\quad a\in L.
\end{equation}
In particular under (A) and (R), $\gamma$ remains transcendental over $B$ after adjoining every number
\[
            \exp^{\circ n}\big((1+i)r\big),
               \qquad n\ge1,\quad r\in(k\cap\mathbb R)\setminus\{0\}.
\]
It also remains transcendental over at least one of $\acl B(\exp K)$ and $\acl B(\log K^\times)$.
\end{corollary}

\begin{proof}
Set $A=\acl(B\overline B)$. This tight field still satisfies
$D_A\cap K=D_K$ and $\exp(D_A)\cap K^\times=\exp D_K$. Indeed if $u+v\in K$ with $u\in D_B$, $v\in D_{\overline B}$, then both belong to $K$ by intersection. Apply the same argument to a product of the exponentials and use \eqref{eq:conditions}.

We claim that $A$ and $\T$ are linearly disjoint over $K$. Starting with $C=K$, suppose $C$ is a tight stage linearly disjoint from $A$ over $K$. In a nontrivial elementary step take $t\notin D_C$ with $t$ or $e^t$ in $C$. If $t\in D_{\acl(AC)}$, write $t=d+v$ with $d\in D_C$, $v\in D_A$. In the first case $v\in A\cap C=K$ and so $v\in D_K$. In the second case $e^v\in K^\times$ and $e^v\in\exp D_K$, again giving $v\in D_K$ since the kernel is in $D_K$. Either conclusion contradicts the choice of $t$. Hence the new transcendence degree is one even over $\acl(AC)$, by Lemma~\ref{l:lattice}. Linear disjointness persists by algebraic closedness of $K$ and independence of transcendence bases. Take the union of finite steps.

It follows that transcendence bases of $B,\overline B,\T$ over $K$ are jointly independent. Therefore $\acl(B\T)\cap\acl(\overline B\T)=\T$. If $a$ belongs to $\acl(BL)$, reality puts it in this intersection, and $\acl(BL)\cap\T=L$ by the same independence. This proves \eqref{eq:trans}.

For the iterates, begin with the two rational spaces $(1+i)(k\cap\mathbb R)$ and $(1-i)(k\cap\mathbb R)$. They form a direct sum disjoint from $D_K$, since $\exp D_K\subseteq\Pp^\times$ and (R) excludes exponentials of nonzero algebraic numbers from $\Pp$ by Hermite--Lindemann. Exponentiating bases on the two sides gives independent elements over $K$ by Lemma~\ref{l:lattice}. The combined first stage is tight and all its internal arguments lie in $K$.

The first outputs for all nonzero inputs, including rational multiples, are distinct nonconstant Laurent monomials on any finite list after clearing denominators and rescaling the basis. They are linearly independent modulo $K$ over $\Q$ by independence of the basis exponentials. Thus their exponentials are jointly algebraically independent over the combined first stage. At each later step the newest outputs are independent over the preceding field, which contains all arguments used so far. The same rank argument applies again. The two conjugate fields of iterates over $K$ consequently intersect in $K$, even after taking their algebraic closures. The restriction $r\ne0$ prevents the iteration from introducing $e$ on both sides. Reality excludes $\gamma$ from each field and \eqref{eq:trans} applies.

Finally the classes of $K$ and $\log K^\times$ in $\C/D_K$ meet trivially. By the rank equality their two fields of outputs over $K$ are tight and intersect in $K$, as seen by taking bases and clearing denominators. Since $\gamma\notin K$, at least one excludes $\gamma$. Apply \eqref{eq:trans} again.
\end{proof}

\section{What a proof over the full closure still requires}
By \eqref{eq:kirby}, one sufficient and necessary condition is that for every finite tuple $z$,
\begin{equation}\label{eq:goal}
             \rk_\C\{\dd\gamma,\omega(z_1),\ldots,\omega(z_n)\}
                          =1+r_{\Pp}(z).
\end{equation}
It suffices to test finite tight graph fields over $K$. Indeed, if $\gamma\in\E$ then $\acl(KF_\gamma)$ is tight, has finite transcendence degree over $K$ and contains $\gamma$. One may further require its new basis of arguments modulo $D_K$ to consist of real and purely imaginary numbers. The quotient of argument spaces is conjugation-stable, and adding and subtracting conjugates gives such lifts of eigenbases. Conversely any tight field is contained in $\E$. Thus one remaining issue is a numerical comparison for \emph{conjugation-stable} systems. Every nontrivial tight extension of $K$ stable under conjugation fails the intersection test in Theorem~\ref{th:extend}.

For instance the positive real solution $u$ of $ue^u=1$ is outside $K$ by the seed argument. Its graph gives a conjugation-stable tight extension $\acl K(u)$ of dimension one. We have not proved that $\gamma$ is transcendental over $K(u)$. Even the simpler field $K(e)$ is beyond the exclusion above. Indeed $1\notin D_K$ by \eqref{eq:K}, since $e\in\Pp$ would imply $1\in\LL$. In particular $\acl K(e)$ is another tight extension of dimension one.

At the step of testing a polynomial at the actual comparison in \cite{atc}, the coefficients are built from fixed rational-system periods. The substitution of arbitrary solutions to implicit exponential equations for these coefficients would require a new argument. In fact an unrestricted extension of the entire independence statement there to $\E$ is false by the row $\log(2\pi)$. For \eqref{eq:goal} one needs to distinguish the row at $1$ from the row at $0$.

There is a further check on the logical scope of (A). Fix any finite list of the free coordinates from \cite[Corollary 131.2]{atc}, choosing the Tate member and replacing $\xi$ by $\ell$ as above. Include $\gamma$ and $\ell$. Over $\Pp$, we can replace $\gamma$ by an element of $\E$ preserving algebraic independence of the list. Indeed take exponentials of an infinite rationally independent set in $k$. Its span meets $\LL$ trivially by Hermite--Lindemann, so (R) makes the exponentials independent over $\Pp$. One remains transcendental over the other finitely many coordinates. This replacement tests only the finite algebraic independence data. It need not preserve the analytic identities defining the actual coefficients. Those identities or an additional comparison must enter any argument that distinguishes $\gamma$ by more than this data.

\end{document}